\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[hmargin=1in,vmargin=0.9in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Private information can first appear at any prescribed blocklength},
  pdfauthor={Sayed Barez},pdfsubject={Quantum Shannon theory and private information}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\calP}{\mathcal P}
\newcommand{\one}{\mathbf 1}
\newcommand{\head}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\allowdisplaybreaks[2]
\title{Private information can first appear at any prescribed blocklength}
\author{Sayed Barez}
\date{}

\begin{document}
\maketitle
\begin{abstract}
For every integer \(N\ge2\), we construct a memoryless channel with one classical input bit, one classical output bit at Bob and one qubit at Eve whose optimized private information is zero at every blocklength below \(N\) and strictly positive at \(N\). The channel has rational entries and full-rank conditional states, and its private capacity can approach Bob's ordinary communication capacity arbitrarily closely in ratio. An explicit rational example has first positive blocklength \(2^{64}\) and capacity ratio greater than \(0.998468518\). The proof compares the output entropy Hessians on every signed variation of the block input law. Repeating a sign with small opposite biases gives the first positive payoff. We also compute the limiting transition profile over all stochastic encoders and give a two-use violation of additivity for a channel that is strictly less noisy at one use for classical auxiliaries.
\end{abstract}

\section{Model and main results}\label{sec:model}
For a classical-input memoryless wiretap channel with outputs \(B\) at Bob and \(E\) at Eve, define
\[
 \calP_m=\max_{U\to X^m}\bigl\{I(U:B^m)-I(U:E^m)\bigr\},
 \qquad \calP=\sup_{m\ge1}\frac{\calP_m}{m}.
\]
The maximization permits every finite classical auxiliary \(U\) and every stochastic encoder on the whole block. The usual finite-ensemble cardinality bound ensures that the maximum is attained \cite[Lemma 2]{TBR}. Independent encoders on disjoint blocks give superadditivity and identify the supremum with the limit of \(\calP_m/m\). The private coding theorem identifies this quantity with the private capacity of the specified wiretap channel \cite[Theorem 1]{D}. Eve receives the declared output register, and all logarithms are natural. Informations and rates are measured in nats.

The channel studied here has inputs \(x\in\{-1,1\}\), classical outputs \(y\in\{-1,1\}\) at Bob, and a real qubit density matrix \(e_x\) at Eve. The conditional joint output is the product of the two marginals
\begin{equation}\label{eq:channel}\tag{1}
 \Pr(Y=y\mid X=x)=\frac{1+dxy}{2},\qquad
 e_x=\begin{pmatrix}1-t & sx\sqrt{t(1-t)}\\ sx\sqrt{t(1-t)} & t\end{pmatrix},
\end{equation}
where \(0<t<1/2\), \(0<d<1\) and \(0<s\le1\). For \(s<1\) the conditional outputs have full rank. With \(h\) the binary entropy, put
\[
 L=\ln(1/t),\qquad u=s^2t,\qquad A=\frac{d^2}{2u},\qquad
 C_B=\ln 2-h((1+d)/2).
\]
The quantity \(C_B\) is Bob's ordinary capacity. In asymptotic statements \(t\) tends to zero with \(s\) fixed.

\begin{theorem}[Prescribed first positive blocklength]\label{th:integer}
For every integer $N\ge2$ and every $0<\eta<1$ there is a channel \eqref{eq:channel} with real rational entries and full-rank conditional states such that
\[
  \calP_1=\cdots=\calP_{N-1}=0,\qquad
  \calP_N>0,\qquad \calP>(1-\eta)C_B>0.
\]
The uniform classical source has the same property. The construction may fix $s=4/5$ throughout.
\end{theorem}

The proof of Theorem~\ref{th:integer} is in Section~\ref{sec:exact}. The exact-arithmetic example there uses \(N=2^{64}\), with both absolute rates below \(2^{-32754}\) nats per use. The onset is a statement about the optimized information quantity \(\calP_m\). Operational coding rates are given by its regularization.

Tikku, Berta and Renes gave binary classical-input examples where private information vanishes at one use and is positive at a longer blocklength \cite[Section 6]{TBR}. Hayashi and Salek give further results for covariant wiretap channels and block encoders \cite{HS}. Here Bob's noise and Eve's states vary independently. This lets us control the entropy curvature for every block input distribution and place the first positive block at any specified integer. The following theorem quantifies the transition and matches the asymptotic upper bound over all encoders by a single repeated sign.

\begin{theorem}[First positive block and rate profile]\label{th:onset}
Assume $A=cL+O(1)$ for a constant $0<c<1$. Let $m_*=\min\{m:\calP_m>0\}$. Then
\[
               m_*\sim\frac{e^{-A}}{u},\qquad
               \calP/C_B\longrightarrow 1.                         \tag{2}
\]
For any $m=m(t)\to\infty$ with $m\le t^{-\alpha}$ for some fixed $\alpha<1$, set $z=A+\ln(mu)$. Then
\[
       \frac{\calP_m}{mu}=\Phi(z)+o(1),\qquad
       \Phi(z)=
       \begin{cases}
        0 & z\le0,\\
        z-1+e^{-z} & z>0.
       \end{cases}                                                 \tag{3}
\]
In particular at $m=\lfloor t^{-a}\rfloor$, $0<a<1$, the fraction $\calP_m/(m C_B)$ tends to $(a+c-1)_+/c$. The zero assertion in (2) is exact. For each fixed $0<\epsilon<1$ and sufficiently small t, every block of length at most $(1-\epsilon)e^{-A}/u$ has zero private information.
\end{theorem}

The proof of exact zero is separate from the asymptotic calculation. A small error in the latter cannot establish a single vanishing block. For example, setting $s=1$ and $d^2=t\ln(1/t)$ gives $m_*\sim 1/\sqrt t$. At each fixed $y>1$, a block of length $\lfloor y/\sqrt t\rfloor$ has private information asymptotic to $\sqrt t\,(y\ln y-y+1)$ nats. While the rate ratio tends to one, $C_B$ itself tends to zero. The channel varies with the requested delay.

\head{Uniform classical source}
For Alice holding a fair input bit and with the same conditional product outputs, the optimal \(m\)-copy one-way key expression before division by \(m\) equals $\calP_m$. The upper bound follows by conditioning on the public label. For the converse, choose an optimal block ensemble, translate every string by a uniformly chosen sign vector, and reveal that vector. Alice's input is now uniform, so the joint law can be generated in the required direction by a classical stochastic map from her actual input. The sign shifts just relabel Bob and conjugate Eve by diagonal unitaries. The conditional objective is unchanged. Apply Devetak and Winter \cite[Theorem 6]{DW} for the rate. For \(s<1\) the resulting product source has full rank.

\section{A curvature comparison proving exact zero}\label{sec:curvature}
For any law \(p\) of \(m\) signs, let $B(p),E(p)$ be its two average output states. Define $f(p)=S(B(p))-S(E(p))$. The payoff of an ensemble $p=\sum_j r_j p_j$ is precisely
$f(p)-\sum_j r_j f(p_j)$. Hence $\calP_m=0$ exactly when f is convex. In the interior consider any real variation $\dot p$ of total mass zero. For a subset S of positions put
\[
            v_S=\sum_x\dot p(x)\prod_{i\in S}x_i,\qquad v_\varnothing=0 .
\]
For a positive definite matrix $\rho$ and Hermitian variation H write
\[
  \mathcal J_\rho(H)=\int_0^\infty
          \Tr\big[H(\rho+r\one)^{-1}H(\rho+r\one)^{-1}\big]\,dr .
\]
This is the negative second derivative of entropy along a trace-preserving line, by differentiating the integral formula for the logarithm. Both outputs are positive definite for interior p. When $s=1$, the two single-site pure vectors are linearly independent and their product vectors span. Write $J_B,J_E$ for the corresponding forms at $B(p),E(p)$ with variations $B(\dot p),E(\dot p)$.

\subsection{The classical form}
Let $\nu_x$ be the product output for string x and let $\dot B=B(\dot p)$. Convexity of the reciprocal gives
\[
         J_B\le\max_x\sum_y\frac{\dot B(y)^2}{\nu_x(y)} .
\]
Under $\nu_x$ the products on S of $(y_i-dx_i)/\sqrt{1-d^2}$ are an orthonormal basis. The coefficient of $\dot B/\nu_x$ in that basis is
\[
 \left(\frac{d}{\sqrt{1-d^2}}\right)^{|S|}
            \sum_{T\subseteq S} v_T\prod_{i\in S\setminus T}(-x_i).
\]
By Cauchy--Schwarz with weights $\eps^{|S\setminus T|}$, then summing first over S containing T,
\[
 J_B\le (1+D/\eps)^m\sum_{T\ne\varnothing}D^{|T|} v_T^2,
              \qquad D=(1+\eps)d^2/(1-d^2).                        \tag{4}
\]
For the asymptotic calculation take $\eps=L^{-2}$. Uniformly for $m\le t^{-\alpha}$, $\alpha<1$, and $A=O(L)$, we have $(1+D/\eps)^m=1+o(L^{-2})$. The coefficient of $\sum_i v_{\{i\}}^2$ is at most $d^2+o(t)$.

\subsection{The vacuum cross term}
Index the standard basis of Eve's space by subsets. The empty set is called the vacuum. Put
\[
 a=(1-t)^m,\qquad b=t(1-t)^{m-1}(1-s^2+ms^2).
\]
For $\rho=E(p)$ the vacuum diagonal is a. The norm of the one-excitation compression is at most b, since it equals $t(1-t)^{m-1}[(1-s^2)\one+s^2\E_p xx^{\mathsf T}]$. For $H=E(\dot p)$ the vacuum diagonal is zero and the squared norm of the row from the vacuum to the one-excitation space is
$u(1-t)^{2m-1}\sum_i v_{\{i\}}^2$.

Let w be the real unit direction of this row when nonzero. Compress $M=\rho+r\one$ to the vacuum and w, with entries $a+r,z,b'+r$ and $b'\le b$. Use a test X supported on these two vectors with entries $-2z/(a+r),1,1,0$. Hilbert--Schmidt Cauchy--Schwarz gives
\[
 \Tr[HM^{-1}HM^{-1}]\ge
       \frac{|\Tr HX|^2}{\Tr[XMXM]},\qquad
 \Tr[XMXM]=2[(a+r)(b'+r)-z^2]\le2(a+r)(b+r).
\]
The top-left entry of X changes only the denominator. Integration yields
\[
 J_E\ge 2u(1-t)^{2m-1}\frac{\ln(a/b)}{a-b}
                          \sum_i v_{\{i\}}^2 .                     \tag{5}
\]
Use the continuous quotient at equality. For $m\to\infty$ and $m\le t^{-\alpha}$ the coefficient is
$2u[\ln(1/(mu))+o(1)]$. In fact $a/b=(1-t)/(t(1-s^2+ms^2))$ and $mtL\to0$.

\subsection{All higher terms}
For a subset J let
\[
   D_J'=2^{|J|+1}\binom m{|J|}t^{|J|}.
\]
Then $\rho\le D'=\diag(D'_J)$. Indeed $\rho_{JJ}\le t^{|J|}$, so the trace of the diagonal rescaling by $(D')^{-1/2}$ is at most $\sum_{j=0}^m 2^{-j-1}\le1$. Inverting after adding r and taking the tensor product with the transpose preserves the resulting positive order. Equivalently use the quadratic form on the vectorization of H. Thus
\[
 J_E\ge\sum_{J,K}\frac{|H_{JK}|^2}{\max(D'_J,D'_K)}
\]
by integrating the product of the two scalar resolvents. For each T of size $l\ge2$ take one disjoint split into J and K of sizes $\lfloor l/2\rfloor,\lceil l/2\rceil$. Different T use different matrix entries, and
\[
 |H_{JK}|^2=u^l(1-t)^{2m-l}v_T^2,\qquad
 \max(D'_J,D'_K)\le 2(2mt)^{\lfloor l/2\rfloor}
\]
provided \(2mt<1\). When \((1-t)^{2m}\ge1/2\) we obtain
\[
               J_E\ge\frac14\sum_{|T|\ge2}
                u^{|T|}(2mt)^{-\lfloor |T|/2\rfloor}v_T^2.          \tag{6}
\]

\head{Combining the estimates}
Take weight $1-L^{-2}$ on (5) and $L^{-2}$ on (6). For $l\ge2$ this dominates (4) on all terms of degree l: $D/u=O_s(L)$, $\lfloor l/2\rfloor\ge l/3$, and $(2mt)^{-1/3}/L$ grows faster than any power of L. This comparison is uniform even when $l=m$ grows. For any fixed $\eps\in(0,1)$ choose
\[
                     m=\left\lfloor(1-\eps)e^{-A}/u\right\rfloor .
\]
Under the assumptions of Theorem~\ref{th:onset}, $m\to\infty$ and $m\le t^{-\alpha}$ for some $\alpha<1$. The difference of degree-one coefficients in the lower bound for $J_E$ and the upper bound for $J_B$ is at least $2u[-\ln(1-\eps)+o(1)]>0$. Hence f is convex on the interior by the second-derivative test, and on the full simplex by continuity. Padding a shorter input with fixed letters cannot change its payoff. We have proved exact vanishing through this m for arbitrary stochastic encoders.

\section{The optimal block profile}
We now compute the maximum itself. The following estimates hold for every law p, uniformly for $m\le t^{-\alpha}$ with $\alpha<1$ and $A=O(L)$. Put
\[
 \mu=\E_p x,\quad C=\frac{\E_p xx^{\mathsf T}-\mu\mu^{\mathsf T}}{m},
 \quad v=mu,\quad \kappa=(1-s^2)/s^2,\quad R=C+\frac{\kappa}{m}\one .
\]
Here $v=m\cdot u$ is scalar. For a positive semidefinite matrix use $g(R)=\Tr(R-R\ln R)$ with $0\ln0=0$.

\begin{lemma}\label{lem:profile}
Uniformly in p,
\begin{align}
 S(B(p))&=m\ln2-\tfrac12 d^2\|\mu\|^2+o(v),\tag{7}\\
 S(E(p))&=v\ln(1/v)\Tr R+v g(R)+o(v).\tag{8}
\end{align}
\end{lemma}
\begin{proof}
For Bob the one-bit entropies give (7) up to $O(md^4)$ and the total correlation of the outputs. By the chain rule the latter is at most $\sum_i I(Y_i:Y_{<i})$. For a binary output of mean in $[-d,d]$ the entropy loss on conditioning is at most a constant times the variance of its conditional mean, by the second derivative bound on that interval. This gives
\[
 I(Y_i:Y_{<i})\le C_0d^2\,\E(\E[X_i|Y_{<i}]-\mu_i)^2
       \le 2C_0d^2 I(X_i:Y_{<i})\le 2C_0d^2(i-1) C_B
\]
by Pinsker and the memoryless channel bound on the first $i-1$ letters. The sum is $O(m^2d^4)=o(v)$.

For Eve first pinch between weights at most one and the higher weights. The high sector has probability $q=O((mt)^2)$ since the weights have binomial law. The entropy increase under this pinching is between zero and $h(q)$, by coherently recording the sector and using the entropy triangle inequality. The contribution of the high block to the new entropy is at most the contribution of its diagonal, hence at most
\[
  \E\left[\one_{\{J\ge2\}}\big(J L+(m-J)\ln(1/(1-t))\big)\right]
               =O((mt)^2(1+L))
\]
for $J\sim{\rm Bin}(m,t)$, using the second factorial moment. This avoids multiplying the tail by the full Hilbert space log dimension.

The low block has exact Schur complement against the vacuum equal to
\[
 S_0=t(1-t)^{m-1}[(1-s^2)\one+s^2m C]
                         =v(1-t)^{m-1}R .
\]
Indeed its off-diagonal vacuum column is $w=s\sqrt{t(1-t)}(1-t)^{m-1}\mu$. With vacuum entry a, the block is a congruence of $\diag(a,S_0)$ by the identity with extra lower-left column $w/a$ of norm $O(\sqrt{mt})$. By the singular value min--max principle all its ordered eigenvalues are within multiplicative factors $1+O(\sqrt{mt})$ of those of that diagonal matrix. Since $a=1-O(mt)$ and $\Tr S_0=O(mt)$, the m small eigenvalues have total absolute deviation $O((mt)^{3/2})$ from the ordered eigenvalues of $vR$. Their entropy contributions differ by $O((mt)^{3/2}(1+L))$ by scalar entropy continuity on m entries, or by filling the missing mass with one extra coordinate and using the finite alphabet entropy bound. The largest eigenvalue is $1-v\Tr R+O((mt)^{3/2})$ by the trace and the high-sector mass estimate, so it contributes $v\Tr R+O((mt)^{3/2})$. All errors are $o(v)$ in the stated regime. This proves (8).
\end{proof}

\begin{proof}[Proof of the rate profile]
Given an ensemble $p_j$ with weights $r_j$, denote its means by $\mu_j$ and covariance matrices as above by $C_j$. Write
\[
 W=\sum_j r_j(\mu_j-\mu)(\mu_j-\mu)^{\mathsf T}/m,\qquad
           q=\Tr W,\qquad \sum_j r_j C_j=C-W.
\]
In particular $0\le q\le1$. By (7)--(8) the private payoff divided by v is
\[
       zq-\left[g(R)-\sum_j r_j g(R_j)\right]+o(1),
                     \qquad z=A+\ln v .                            \tag{9}
\]
The errors are uniform over the number and priors of the messages. By concavity of g the bracket is at least
\[
  g(R)-g(R-W)=-\int_0^1\Tr[W\ln(R-yW)]\,dy
          \ge -q\int_0^1\ln(1-yq+\kappa/m)\,dy .
\]
Indeed $C-yW\ge0$ has trace at most $1-yq$. The formula follows first with a positive scalar regularization and then by a limit. The right side is at least $q+(1-q)\ln(1-q)-o(1)$ as $m\to\infty$, uniformly in q, since the difference costs at most $\int_0^1\ln(1+\kappa/(mx))\,dx=o(1)$.

For equality to this accuracy use equiprobable messages $j=\pm1$. Draw a single sign of mean $j\sqrt q$ and repeat it at every position. Then $C=ee^{\mathsf T}$ for the unit constant vector e, $W=qC$, and all $C_j=(1-q)C$. Thus both inequalities in the bracket estimate are equalities before the $o(1)$ term. Maximizing over q gives zero for $z\le0$ and $z-1+e^{-z}$ for $z>0$, attained at $q=1-e^{-z}$ in the latter case. This proves (3). For $m=\lceil(1+\eps)e^{-A}/u\rceil$ it is strictly positive for all sufficiently small t. Together with the curvature bound this proves the first assertion of (2).

Since $C_B\sim u A$, (3) gives the stated fractional profile. Fix $a<1$ close to one and apply the formula with $m=\lfloor t^{-a}\rfloor$. Taking a to one after the lower limit in t shows $\liminf\calP/C_B\ge1$. The reverse inequality follows by ordinary data processing and the memoryless classical capacity bound. This proves Theorem~\ref{th:onset}.
\end{proof}

\section{Proof of the prescribed onset}\label{sec:exact}
\begin{proof}[Proof of Theorem~\ref{th:integer}]
Fix $s^2>1/2$ with $s<1$, for example $s=4/5$. At $m=N-1$ write $r_m=1+(m-1)s^2$. We have $r_m<Ns^2$. Choose
\[
       A=L-\tfrac12\ln(r_m Ns^2)+o(1).
\]
In (5) at this fixed m the degree-one coefficient is $2u[L-\ln r_m+o(1)]$. This is strictly greater than $d^2+o(t)$ because the difference of the bracket and A tends to $\frac12\ln(Ns^2/r_m)>0$. Taking the same weights as for (6) makes f convex. Thus $\calP_m$ and all shorter private informations are zero.

At length N let the input be a repeated sign of mean y. Test the second derivative at $y=0$. Bob's positive form for the derivative in y is at least
\[
                 \frac{Nd^2}{1+(N-1)d^2},                          \tag{10}
\]
by testing the classical score against $\sum_i Y_i$. Indeed its derivative of expectation is Nd and the variance at zero is $N+N(N-1)d^2$.

Eve's two single-use states have purifications of overlap $\sqrt{1-4u(1-t)}$. This follows from the two-dimensional formula for squared fidelity $\Tr(e_+e_-)+2\sqrt{\det e_+\det e_-}$ and Uhlmann's theorem \cite{U}. Put $g=(1-4u(1-t))^{N/2}$. Giving Eve the purifications can only increase her information about any message. For the repeated purified pair the small mixture eigenvalue is
\[
              \tfrac12\left(1-\sqrt{g^2+(1-g^2)y^2}\right).
\]
The negative entropy curvature at zero is
\[
        \frac{1-g^2}{2g}\ln\frac{1+g}{1-g}
                       =2Nu\,[L-\ln(Ns^2)+o(1)].                 \tag{11}
\]
The right side of (10) exceeds (11) for sufficiently small t. Thus two equiprobable messages encoded by small opposite biases give positive private payoff, already against the purified pair. This proves $\calP_N>0$. Since $A=L+O(1)$, the proof of (3) still applies, and the limit $a\uparrow1$ there gives $\calP/C_B\to1$. To obtain rational entries, fix \(s=4/5\), take \(t=r^2/(1+r^2)\) for positive rationals \(r\) tending to zero, and choose a rational \(d\) within \(t^2\) of the prescribed positive square root. Then \(\sqrt{t(1-t)}\) is rational and the perturbation of \(A\) is \(o(1)\). The strict inequalities persist.
\end{proof}

\subsection{An explicit finite certificate}
Here are sufficient inequalities for reproducing a large example without manipulating matrices of size $2^N$. Write $m=N-1$. Use $D$ from (4) and let $\omega\in(0,1)$ be the weight on (6). Suppose $2mt<1$, $(1-t)^{2m}\ge 1/2$, $D\ge u$ and $mD/\eps<1/2$. Let $B_0=(1-mD/\eps)^{-1}$, an upper bound for $(1+D/\eps)^m$. It suffices for zero through m that
\begin{align}
 (1-\omega)(1-2mt)\ln\frac{1-t}{t r_m}
             &> B_0 D/(2u),\nonumber\\
 \omega (u/D)^3 &> 8(2mt).                                         \tag{12}
\end{align}
The first inequality compares (5) to (4) using $0<a-b\le1$ and $(1-t)^{2m-1}\ge1-2mt$. Indeed $tr_m\le mt<1/2<1-t$. For $l\ge2$, write $j=\lfloor l/2\rfloor$. Since $l\le3j$ and $D\ge u$, the coefficient in (6) divided by $D^l$ is at least $[(u/D)^3/(2mt)]^j/4$. Multiplying by $\omega$ makes this greater than $B_0$, by the second inequality of (12). With $4Nu<1/2$, a sufficient condition for positivity at $N$ is
\[
 \frac{A}{1+(N-1)d^2}>
            \frac{\ln(1/(Nu))+2t+8Nu}{1-4Nu}.                      \tag{13}
\]
Indeed $4Nu(1-t)(1-4Nu)\le1-g^2\le4Nu$ by summing a geometric series. Therefore $g\ge1-4Nu$ and
\[
 \ln\frac{1+g}{1-g}=\ln\frac{(1+g)^2}{1-g^2}
 \le \ln(1/(Nu))+2t+8Nu,
\]
using $-\ln(1-x)\le 2x$ for $0\le x\le1/2$. Substitution bounds (11) by $2Nu$ times the right side of (13), while (10) is $2Nu$ times the left side.

For any integer $k\ge2$ with $ku\le1/2$, unmasked repetition gives
\[
 \frac{\calP}{C_B}\ge (1-d^2)
  \left[\frac{1}{1+(k-1)d^2}-\frac{\ln(1/(ku))+1}{A}\right].         \tag{14}
\]
For Bob, the posterior mean of a fair repeated sign has second moment at least (10) with N replaced by k, by the same scalar test. Pinsker gives half that moment as an information lower bound in nats. The entropy of the purified pair mixture is at most $h(ku)$ since $(1-(1-4u(1-t))^{k/2})/2\le ku$ for $k\ge2$ by Bernoulli's inequality. Use \(h(x)\le x\ln(e/x)\) and \(C_B\le d^2/(2(1-d^2))\). If the bracket in (14) is negative the bound holds by nonnegativity of the capacity.

The companion rational check takes
\[
 N=2^{64},\quad t=(1+2^{32768})^{-1},\quad s=4/5,\quad
 \omega=\eps=2^{-110},\quad k=2^{32768-48}.
\]
Set
\[
    d=\frac{243120610159679199541807354295726125522833129801}{2^{16534}} .
\]
The script \texttt{certify.py} evaluates (12)--(14) with directed rational bounds and verifies that the displayed numerator is recovered. For a logarithm it first extracts powers of two. On \(1\le x\le2\), it sets \(z=(x-1)/(x+1)\) and uses the first 60 terms of \(2\sum_{j\ge0}z^{2j+1}/(2j+1)\), bounding the omitted tail by \(2z^{121}/[121(1-z^2)]\). The two degree-one margins multiplied by \(N\) exceed \(0.21874999\), the higher-degree comparison ratio exceeds \(2^{32542}\), and the ratio bound in (14) exceeds \(0.998468518\). The check also gives \(C_B\le d^2/[2(1-d^2)]<2^{-32754}\). Since \(\calP\le C_B\), both rates satisfy this same upper bound. Run \texttt{python -B certify.py} from the expanded source archive to reproduce \texttt{CERTIFICATE.txt}.

\begin{corollary}[Exponential delay in description length]
For every sufficiently large N one can realize the first positive block exactly at N with $O(\log N)$ bits of rational data, while $\calP/C_B\to1$ along this family.
\end{corollary}
\begin{proof}
Set $s=4/5$, $t=1/(1+N^6)$ and $\omega=\eps=N^{-2}$. Target
$A_0=L-\frac12\ln(r_mNs^2)$ with $m=N-1$ and round $\sqrt{2uA_0}$ to a multiple of $N^{-7}$ with absolute error at most $2N^{-7}$. Then $A=A_0+o(N^{-1})$ and $d^2=O(N^{-6}\ln N)$. Each logarithmic margin of (12) and (13) before the small corrections equals
\[
   \tfrac12\ln\frac{Ns^2}{r_m}
       \sim\frac{2s^2-1}{2Ns^2}.
\]
The factors $B_0$, $D/d^2$, $(1-\omega)(1-2mt)$ and the corrections in (13) change the margins by at most $O(N^{-2}\ln^2 N)$. Also $\omega(u/D)^3/(2mt)\to\infty$. Thus both tests hold. Taking $k=\lfloor1/(uL^3)\rfloor$ in (14) gives the ratio limit, since $kd^2\to0$ and $\ln(1/(ku))=O(\ln L)$. The square root in (1) is rational with denominator $1+N^6$. All entries have the claimed description length.
\end{proof}

\section{One-use less-noisy order and two-use nonadditivity}\label{sec:order}
\begin{theorem}[Less noisy at one use]\label{th:less}
Fix $0<s<1$. For $A=L+C_s+o(1)$ with a sufficiently large finite constant $C_s$, Bob is strictly less noisy at one use in the sense $I(U:B)> I(U:E)$ for every classical U correlated with X. Yet
\[
 0<\calP_1=O_s(t),\qquad \calP/C_B\to1,\qquad
              \calP_m/(m\calP)\to0\quad\text{for each fixed }m .
\]
Here the constant in the first estimate may also depend on the chosen $C_s$. Both this family and that of Theorem~\ref{th:onset} can be chosen with real rational entries.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{th:less}]
Parameterize the one-letter law by its mean $y\in[-1,1]$. For fixed $s<1$ the small eigenvalue of Eve's average is
\[
     \lambda(y)=\tfrac12\left(1-\sqrt{1-4t(1-t)(1-s^2y^2)}\right)
                        =t(1-s^2 y^2)+O_s(t^2).
\]
The expansion holds in two derivatives uniformly. Since $1-s^2y^2\ge1-s^2>0$, differentiating binary entropy gives
\[
    \frac{d^2}{dy^2}h(\lambda(y))=-2uL+O_s(t).
\]
Bob's entropy has second derivative $-d^2/(1-d^2 y^2)$. Choosing the constant $C_s$ sufficiently large makes f strictly concave for all small t. This proves the order by Jensen's inequality, and strictness for a nonconstant conditional mean. The curvature of f is $O_s(t)$ so all its Jensen gaps are $O_s(t)$. For fixed m the quantity z in (9) is bounded as $t\to0$ and g is bounded on these fixed-size matrices. Thus $\calP_m=O_{m,s}(t)$. For growing m the proof of (3) required only $A=O(L)$, so the capacity ratio again tends to one.

For rational data use $s=1$ or, in the full-rank cases, any fixed rational $0<s<1$. Take $t=r^2/(1+r^2)$ for positive rational r tending to zero. Then $\sqrt{t(1-t)}$ is rational. Choose d rational approximating the prescribed positive square root to within $t^2$, leaving $A$ unchanged up to $o(1)$. This also proves the rational variant of Theorem~\ref{th:onset}.
\end{proof}

An example of the distinction between the two theorems is $c=1/2$ in Theorem~\ref{th:onset}. For small t, Eve dominates all message auxiliaries up to just below the first positive block. In Theorem~\ref{th:less} Bob dominates every one-letter auxiliary and the positive one-use answer still captures a vanishing fraction of the asymptotic rate. 

\subsection{An explicit two-use answer to the additivity question}
Tikku, Berta and Renes \cite[Sections 3 and 7, pp. 3--4 and 8--9]{TBR} ask whether more-capable and less-noisy wiretap channels have additive private information. For their classical-input definitions, the answer is negative even in the following small example. The two-use gap follows directly from one-letter curvature and a measurement on the joint qubit output.

\begin{theorem}\label{th:tiny}
For a sign x, Bob gets x with probability $21/40$ and $-x$ otherwise. Eve receives
\[
          e_x=\frac1{81925}
                 \begin{pmatrix}81920&512x\\512x&5\end{pmatrix}.
\]
These are the marginals of the product output in \eqref{eq:channel} with $s=4/5$, $t=1/16385$ and $d=1/20$. Bob is strictly less noisy at one use for classical auxiliaries. Nevertheless $\calP_2>2\calP_1$.
\end{theorem}
\begin{proof}
Put $w=t(1-t)$, $Z=1-2\lambda(y)$ with $\lambda$ as in Section~\ref{sec:order}. Thus $\lambda(1-\lambda)=w(1-s^2 y^2)$ and $Z\ge1-2t$. Direct differentiation gives
\[
 \lambda'=-2ws^2y/Z,\qquad
 \lambda''=-2ws^2/Z+8w^2s^4 y^2/Z^3.
\]
Consequently, for $-1\le y\le1$,
\[
 -\frac{d^2}{dy^2}h(\lambda(y))\le
 \frac{2ws^2}{Z}\ln\frac{1}{w(1-s^2)}
       +\frac{4ws^4}{Z^2(1-s^2)}<\frac1{800}.
\]
For the strict bound use $1/17000<w<1/16000$, $Z>0.99$ and $\ln(17000\cdot25/9)<11$. Bob's negative entropy curvature is at least $1/400$. Thus f is strictly concave and even. By Jensen and the chord between the endpoints, the optimal one-use choice is a fair unprocessed bit, so $\calP_1=I(X:B)-I(X:E)$ for that bit.

Send the same fair sign twice. The payoff minus $2\calP_1$ equals
$I(E_1:E_2)-I(B_1:B_2)$ by conditional independence. Bob's two observations have correlation $d^2$, so their mutual information is at most $d^4$ by the classical relative entropy bound by chi-square divergence. To lower bound Eve's mutual information, compare her joint state with the product of its marginals. Measure the two orthogonal directions $(|01\rangle\pm|10\rangle)/\sqrt2$ and the remaining projection. The two probabilities are $w(1\pm s^2)$ on the joint state, and $w,w$ on the product. The remaining probability is identical. Relative entropy data processing gives
\[
  I(E_1:E_2)\ \ge\ w[(1+s^2)\ln(1+s^2)+(1-s^2)\ln(1-s^2)]
                      \ \ge\ ws^4\ >\ d^4 .
\]
The middle inequality follows by integrating the second derivative $2/(1-z^2)\ge2$ from zero. This proves the strict gap.
\end{proof}

\end{document}